\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Sampling boundary trees]{Sampling boundary trees and a necessary interior segment at a spatial hull volume maximum}
\begin{abstract}
An embedded finite tree of rectifiable arcs maximizing
the volume of its convex hull at fixed Hausdorff length
in space cannot branch while lying entirely on the hull
boundary. More generally, from no junction can all
three branches consist of initial straight stems followed
by boundary trees. We approximate each boundary tree
by a tree in the edge graph of a sampled hull, with
simultaneous bounds on finitely many projected lengths.
The result implies that any branching finite maximizer
with one-sided tangent limits at junctions would give
arbitrarily fine counterexamples to the spatial prescribed
segment conjecture.
\end{abstract}
\maketitle

\section{Statement}
Use $W(E)=6\vol_3(\conv E)$ and write $M$ for the
maximum over compact connected spatial sets of Hausdorff
length at most one. Consider an embedded finite tree $E$
of rectifiable arcs attaining $M$, with outgoing unit
tangent limits at its junctions. Suppress degree two
vertices. All junctions are trivalent with the three
outgoing tangents summing to zero by the shortening
argument of \cite{Leaves}. We have $M\ge1/(3\sqrt3\pi)$
by the unit-length helix. Put $K=\conv E$.

\begin{theorem}\label{main}
There is no junction $o$ for which each of the three
closed branches from $o$ consists of a single straight
initial segment, possibly of length zero, followed
by a finite tree on $\partial K$. The latter tree may
be a point. The initial segment meets that tree just
at its terminal point.
\end{theorem}

In particular if $E$ branches it has a straight
subarc of positive length in the interior of $K$.
Indeed otherwise it lies on the boundary: any open
interval of an arc in the interior must be straight,
since replacing a compact subinterval by a chord
preserves every extreme point of the hull and allows
scaling up if any length was saved. An interior junction
also has such intervals. The theorem covers the
four-leaf case of the reduction in \cite{Leaves}, for
which a branch can itself have a junction. In the
three-leaf case the more specific return chord statement
is in \cite{Trace}.

\begin{corollary}\label{gori}
Existence of a branching $E$ as above implies failure
of the spatial assertion of Gori for arbitrarily fine
lists of prescribed positive lengths of sum one.
\end{corollary}
\begin{proof}
Apply the curvature test of \cite{Curve} at an interior
point of the straight subarc. Alternatively retain
a short part of that segment as a single step and
approximate everything else arbitrarily finely. The
fixed step incurs a strictly positive penalty for the
signed bound of \cite{Curve}, while the approximating
volume tends to $M$.
\end{proof}

\section{Boundary trees in a sampled hull}
For a finite rectifiable tree $F$ write $P_z(F)$ for
the sum of projected traversal lengths of its arcs on
the plane perpendicular to the unit vector $z$.
We allow marks at interior arc points by subdivision.

\begin{lemma}\label{sample}
Let finitely many pairwise disjoint embedded finite
trees on the boundary of a convex body in $\R^3$ have
rectifiable arcs, at most trivalent vertices and one
marked point each. Allow singleton trees. There are
finite sets of sites, one group for each tree, with
the following properties along a sequence.
\begin{enumerate}
\item The groups converge to their respective trees
in Hausdorff distance, with chosen sites approaching
the marks.
\item All sites are vertices of their common hull.
Each group has a spanning tree using exposed hull edges.
\item For each of finitely many prescribed $z$, the
upper limit of the projected length of each spanning
tree is at most the corresponding $P_z(F)$.
\end{enumerate}
The sites may leave the original surface.
\end{lemma}

\begin{proof}
First apply the surface smoothing in \cite[Section 2]{Trace}
to the entire boundary. Recall that the gauge about
an interior point is mollified and a small positive
quadratic is added. Radial projection to level one
preserves all incidences, and velocities on each arc
converge in $L^1$. Indeed the radial scale tends
uniformly to one, and its arclength derivative tends
to zero almost everywhere with uniform bound because
every limiting subgradient of the gauge annihilates the
two-sided arc derivative. It suffices by a diagonal
choice to work on a fixed smooth strictly convex
surface with positive curvatures.

At each nonsingleton tree take all vertices including
the mark, inserting a degree two vertex if necessary.
Choose pairwise disjoint small open caps about them
using planes parallel to the tangent planes.
Their closures can be confined to arbitrarily small
neighborhoods by strict convexity. For each incident
arc fix a small initial portion at the vertex, disjoint
in parameter from the portion at its other end.
Choose the caps so small that the closed caps avoid
all nonincident arcs and all parts outside the chosen
initial portions. This is possible by compactness.
Leave singleton trees unchanged and away from the caps.

Now approximate each full arc separately by a smooth
regular simple arc on the surface, including its ends
inside the appropriate open caps. Use the trace
construction in \cite[Section 2]{Trace}: lift short
chords radially, perturb finitely many nodes to avoid
overlaps, erase loops and round corners. This preserves
the projected upper bounds to arbitrary accuracy and
the arcs can be kept arbitrarily close in the original
order, allowing pauses. In particular loop deletion
only skips parameter intervals of vanishing diameter
by uniform continuity of the inverse of the original
embedding. These separate approximations can be chosen
disjoint outside the caps. In detail, take smaller
closed caps inside the open ones still containing
the corresponding vertices in their relative interiors.
The parts of distinct original arcs outside the smaller
cap interiors are compact and disjoint. Their positive
separation and the clearance between the cap boundaries
give the assertion for sufficiently close approximations.
The prescribed avoidance outside initial portions is
also retained.

For each arc keep the interval from its last exit
from the cap at the first end to its first entry into
the cap at the last end, using the last and first
\emph{closed} cap contacts. They occur in that order
by the choice of initial portions. The retained arcs
are mutually disjoint with interiors strictly outside
all closed caps. Their end sites lie in the corresponding
cutting planes. Loss of the omitted portions is
arbitrarily small in Hausdorff distance as the initial
portions shrink. No transversality of a cap crossing
is required.

Take sufficiently dense ordered samples of these
retained smooth arcs, including their ends. By the
exposure argument of \cite{Trace}, consecutive samples
are exposed edges of the common finite hull. Briefly,
tilt the supporting normal at the first point by a
small multiple of its unit tangent so that the two
values agree. The functional is strictly concave
locally along the arc by positive normal curvature.
It is strictly smaller outside the intervening interval
locally, and on the complementary compact portions
by unique exposure and sufficiently fine sampling.
This applies also at the retained endpoints. All sites
are exposed by strict convexity.

At each former vertex of degree two or three there
are exactly two or three end sites in its cutting
plane. All other sites lie strictly on the opposite
side from the open cap. Thus the two sites span an
exposed edge or the three span a triangular exposed
face, since a strictly convex surface contains no
three collinear points. In a triangle choose any
two sides. These new edges join the ordered lists
into a tree: contracting each of the small connecting
trees recovers the original subdivided tree. They
cost at most twice the diameter of each closed cap
in every projection. At a marked vertex choose any
one of its sites. The case of only a single isolated
point is immediate. The successive approximation
choices and a diagonal sequence prove the lemma.
\end{proof}

\section{The four colours}
Assume the configuration in Theorem~\ref{main}.
Set $o=0$, and let $u_a$ be the three outgoing unit
tangents, $a=1,2,3$. Let $z_a$ be the cyclic differences
$(u_b-u_c)/\sqrt3$. The three boundary trees span $K$:
they contain $o$ if any stem has length zero, and
otherwise $o$ is a convex combination of the other
stem ends with weights proportional to reciprocal
lengths by balance. Trim an initial length tending
to zero on any branch starting immediately on the
boundary, before the next vertex. The remaining boundary
trees are disjoint. Mark their entry points from the
root and apply Lemma~\ref{sample} with the three
directions $z_a$. Join each marked site to the formal
root by one edge. Omit the root from the sampled hull.

The resulting formal tree has edge vectors $v_i$ directed
outwards. The hulls tend to $K$, and
\[
      \limsup\sum_i |z_a\times v_i|\le S_a=P_{z_a}(E)
\]
because the three connections converge to the specified
stems. Write $b_a$ for the indicator of membership in
branch $a$ and $s_i$ for the indicator of descent through
edge $i$ at each sampled vertex. The position of a
vertex is $\sum_i s_i v_i$. Triangulate the hull with
its own vertices. For scalar functions $f,g,h$ on
these sites let $[f,g,h]$ denote the sum over outward
triangles of the determinants with rows $(f,g,h)$
at the three vertices. Then
\[
               c_{aij}=[b_a,s_i,s_j],\qquad
               \sum_a c_{aij}=0
\]
by cancellation around edges.

We claim $|c_{aij}|\le1$. Mark the three edges whose
descendants these indicators describe, using the root
connection for $b_a$. Repeated edges give zero directly.
Otherwise deletion leaves four components. A nonroot
component is connected by retained hull edges because
every formal edge away from the root connections belongs
to the hull graph. More explicitly, the three indicator
bits start empty at the root, each appearing for the
first time on a unique edge. For any occurring nonempty
set of bits, consider the edge where one root path first
acquires that whole set. Every other path ending with
the same set must traverse that edge, since it introduces
a particular bit. From its head onward the bits stay
constant. This proves connectivity without using the
omitted root.

If all four colours occur, at least three are therefore
connected. If a colour is absent the coefficient vanishes.
The four-colour lemma of \cite{J} gives the claim:
the determinant sum reduces up to sign to the signed
count of triangles using three specified colours.
Contracting the three connected colour trees after
adding a centre in each such triangle gives a planar
$K_{3,r}$, so there are at most two triangles, with
opposite signs if there are two.

\section{Pressure contradiction}
By multilinearity the gradients for translation of a
whole group are $g_a=\sum_{i<j}c_{aij}v_i\times v_j$.
They tend to $3M u_a$ as in \cite{J,Trace}. To recall
the limiting argument, the signed triangulation gives
a global affine lower bound for translation by convexity
along each line. Testing positive and negative coordinate
translations bounds the gradients. At fixed translation
$w$, any limiting translated hull is contained in the
hull of the original translated branch and the other
branches, with the root retained on both sides. Thus
any gradient limit $g$ satisfies $M+g\cdot w\le G_a(w)$
for this latter sixfold volume. A connector gives
$G_a(w)\le M(1+|w|)^3$, hence $|g|\le3M$.
At $w=-tu_a$ delete the first length $t$ of the
translated branch and reconnect at cost $o(t)$.
The deleted segment to first order is in the retained
hull because the other branches at distances $2t$
have midpoint $-tu_a+o(t)$. Volume changes by $o(t)$
by comparison using a common interior ball. Therefore
$G_a(-tu_a)\le M-3Mt+o(t)$, identifying the limit.

For each pair the zero-sum coefficients of magnitude
at most one bound their scalar combination by the
range of the three scalar products. The three-projection
estimate of \cite{J} then gives
\[
 \sum_a u_a\cdot g_a
     \le\frac{\sqrt3}{2\pi}
                \sum_a\left(\sum_i|z_a\times v_i|\right)^2 .
\]
Indeed the range against $w$ is
$\sqrt3\sum_a|z_a\cdot w|/2$ and each projected pair
sum is bounded by squared projected length divided by
$\pi$ by the absolute sine inequality. By isotropy
on the original tree the variance lemma of \cite{J}
gives $\sum_a S_a^2\le47/24$. Taking limits yields
\[
              \frac{\sqrt3}{\pi}\le9M
                  \le\frac{\sqrt3}{2\pi}\frac{47}{24},
\]
a contradiction proving Theorem~\ref{main}.

\texttt{Item20JunctionCap.lean} proves the rooted
connectivity assertion for any number of indicators,
assuming monotone sets along edges, root paths and
unique entry for each bit. It also checks the cap
cost and numerical contradiction. The approximations,
planarity and pressure argument are written proofs.

\end{document}